\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Degrees of binary norm equations in a fixed algebraic extension},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Degrees of binary norm equations\\in a fixed algebraic extension}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a computable totally real Galois extension with a
splitting algorithm in which binary quadratic forms realise
every computably enumerable Turing degree.
For every finite extension and every nonzero coefficient
we determine the degree of deciding which elements are
values of the associated norm form.
We prescribe Frobenius at a target prime by inertia at
a prime dividing the coefficient, then use local degrees
to control exactly which obstructions disappear.
The distinction between rational and arbitrary targets
realises every ordered pair of comparable computably
enumerable degrees after a suitable quadratic extension.
The construction also gives smooth three- and four-variable
equations over full rings of algebraic integers.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Can a binary quadratic form have a computable set of
rational values when deciding which elements of its
coefficient field it represents is as hard as the halting
problem? We give such a form using the factorisation
\(73=(9+2\sqrt2)(9-2\sqrt2)\). The two primes in this
factorisation affect rational targets together, while
a target in the field can have odd valuation above
just one of them.

\subsection{Background}

Davis, Putnam and Robinson~\cite{DPR} and
Matiyasevich~\cite{Mat} established undecidability
over the integers with no bound on the number of
variables. Koymans and Pagano~\cite{KP22} treated
infinite rings finitely generated over \(\Z\).
Alp\"oge, Bhargava, Ho and Shnidman~\cite{ABHS52}
proved undecidability for all rings of integers of
number fields using rank stability for abelian varieties.
For few unknowns the domain matters. The preprint
of Sun and Xie~\cite[Theorem 1.1 and Corollary 1.1]{SX}
treats three ordinary integers and one nonnegative
integer, four nonnegative integers and five ordinary
integers. Our extensions have infinite degree.
The problems with three and four unrestricted ordinary
integers are left open.

Miller~\cite{RM19} studies the degrees of Diophantine
problems over subrings of the rationals. We fix a field
and vary one coefficient. Over each number field
deciding the values of a binary form reduces to local
tests~\cite{Quad51}. We control later changes to the
local answers by Chebotarev's theorem~\cite{Cheb51}.
To impose local conditions and produce integral points
at the same time we use Gorodetsky's estimates for
irreducibles with prescribed leading coefficients
and residue classes~\cite{Gor52}.

\subsection{Results}

Let \(W_i\) enumerate the computably enumerable sets with
effective padding. Write \(W(A)\) for their join over
indices in a finite set \(A\), using tagged inputs
\((i,e)\). Write \(\equiv_T\) for computability in both
directions with an oracle. Our field \(F\) has effective
codes for its elements, effective field operations and
an algorithm for factoring univariate polynomials.
It is built with an increasing sequence of marked primes
\(d_i\), starting with \(73\).

For \(E=KF\) with \(K\) a number field and
\(0\ne\alpha\in K\), write \(\mathcal N_C(\alpha)\)
for the targets \(c\in C\) represented by \(X^2-\alpha Y^2\)
over \(E\). Use \(C=E,\Q\) or the positive primes
\(\mathcal P\). At each place \(v\) of \(K\) over a
marked prime \(d_i\) with odd normalised valuation of
\(\alpha\), insert \(i\) in \(I\) if the ramification
index is odd and in \(J\) if it is even.

\begin{restated}{th:classes53}
For every finite extension of the field constructed
in Section~\ref{sec:field53}, with the notation above,
\[
 \mathcal N_E(\alpha)\equiv_T W(I),\qquad
 \mathcal N_{\Q}(\alpha)\equiv_T
 \mathcal N_{\mathcal P}(\alpha)\equiv_T W(I\setminus J).
\]
\end{restated}

For example, the table in Figure~\ref{fig:norm53} has
\(I=J=\{0\}\). The join in the first problem is complete
and the second join is empty. Corollary~\ref{cor:conj53}
gives the finer many-one degrees. The classifications
are for each fixed field and coefficient. Computing
\(I,J\) does not require finding the last activation
among finitely many early assignments in the proof.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Prime in \(\Q(\sqrt2)\) & Ramification in \(K\) &
\(v(\alpha)\) & Index set\\
\midrule
\((9+2\sqrt2)\) & 2 & 1 & \(I\)\\
\((9-2\sqrt2)\) & 1 & 1 & \(J\)\\
\bottomrule
\end{tabular}
\caption{The two primes over \(73\) for
\(K=\Q(\sqrt2,\sqrt{9+2\sqrt2})\) and
\(\alpha=-(9-2\sqrt2)\sqrt{9+2\sqrt2}\).
All places of \(K\) over the same displayed prime
give the same row.}
\label{fig:norm53}
\end{figure}

\begin{restated}{th:gap53}
Every pair \(\mathbf a\le_T\mathbf b\) of computably
enumerable degrees occurs in a totally real quadratic
extension \(E/F\) for one integral coefficient. The
rational and prime target problems have degree
\(\mathbf a\), and the full target problem has degree
\(\mathbf b\). Over \(F\) all three degrees coincide.
\end{restated}

In contrast, when \(d_i\) is unramified in \(K\),
the coefficient \(-d_i\) gives \(I=\{i\}, J=\varnothing\).
We obtain this degree even for a sequence of primes
with the unknowns in the full ring of integers of \(E\).
Theorem~\ref{th:many53} gives the same test on three
and four variables with dense sets of integral points
on positive inputs. Corollary~\ref{cor:index53}
classifies the complexity of deciding which coefficients
give computable problems.
\section{A field with prescribed behaviour at two primes at a time}
\label{sec:field53}

We construct one field and vary a coefficient of a binary
form in it. The two types of primes in the construction
have different roles. A prime \(d_i\) is fixed for each
computably enumerable set \(W_i\). A prime \(p\)
assigned to a question about membership in \(W_i\)
will acquire even local degree only upon a positive answer.
The choice of its Frobenius will also control equations
whose coefficients have yet to be specified.

\begin{lemma}\label{lem:fields53}
Let \(d,p\) be distinct primes congruent to \(1\bmod 24\),
with \(p>256d\) and \(\left(\frac d p\right)=-1\).
Given a finite set \(S\) of odd primes avoiding \(d,p\)
and a bound \(b\), one can construct a totally real
finite Galois extension \(L/\Q\) such that
\begin{enumerate}
\item \(x^2+d y^2=p\) has a point in \(\mathcal O_L^2\).
\item At \(d,p\) the extension is unramified of local
degree twice an odd integer. At \(2\) and all \(q\in S\)
it is unramified of odd local degree.
\item Every nontrivial Galois subfield over \(\Q\)
ramifies at one of two specified primes larger than \(b\).
\end{enumerate}
\end{lemma}
\begin{proof}
Take distinct odd primes \(Q,T,U\) above \(b\), outside
\(S\cup\{d,p\}\), with \(p/d\) a square modulo \(T\).
For example we can use a sufficiently large \(T\)
splitting in \(\Q(\sqrt{dp})\). Put \(g(Y)=p-16dY^2\).
We will use the splitting field of a monic polynomial
\(f\in\Z[Y]\) of large even degree \(n\) together
with the square roots of \(g\) at all its roots.

\paragraph{Leading coefficients and residue classes.}
Over any one of the finitely many residue fields
\(\F_q\) used below we may prescribe the first
\(l=\lfloor n/4\rfloor\) coefficients below the leading
term of a monic irreducible polynomial of degree
\(m=n,n-1\) or \(n-2\), and its invertible residue
modulo a fixed polynomial \(M\) of degree at most two.
Indeed the count for any such choice, by orthogonality
and Gorodetsky~\cite[(3.3) and Lemma 3.1]{Gor52}, is
\[
 \frac{q^m+O(q^{m/2})}{m q^l\varphi(M)}
       +O\left((l+\deg M+1)q^{m/2}/m\right),
\]
where \(\varphi(M)\) counts units and \(\varphi(1)=1\).
This is positive for large \(n\). With a prescribed
monic factor of degree one or two the first \(l\)
coefficients of the complementary factor can be solved
for successively. The only use of a nonconstant \(M\)
will be to prescribe a norm.

Require \(f\) to have the same first \(l\) coefficients
as \(C_n(Y)=2^{n+1}T_n(Y/4)\), where
\(T_n(\cos t)=\cos(nt)\). These polynomials are monic
in positive degrees by the recurrence starting at
\(2,Y\) with successive terms \(YC_k-4C_{k-1}\).

\paragraph{The prescribed completions.}
At \(2,d,p\) take a linear factor and an irreducible
factor of degree \(n-1\), with the linear root nonzero
at \(p\). The roots then split in the unramified
extension of degree \(n-1\). At two all values
\(g(\theta)\) are \(1\bmod8\) and are squares by Hensel
lifting. At \(d\) the residues equal \(p\), a nonsquare
by reciprocity. At \(p\) they equal
\(-d(4\theta)^2\), again nonzero nonsquares.
Nonsquares from the prime field remain nonsquares
in odd degree. Thus in both odd completions we
adjoin exactly the unramified quadratic extension.

For \(q\in S\) choose \(a\) with \(g(a)\) a nonzero
square modulo \(q\). This is possible at \(3\)
by \(p\equiv1\bmod3\). For larger \(q\) the equation
\(X^2+dY^2=p\) has \(q-\left(\frac{-d}q\right)\)
solutions by the norm map, at most two with \(X=0\).
Put \(4a=Y\) for a solution with \(X\ne0\).
Take \(f=(Y-a)h\bmod q\) with \(h\) monic irreducible
of degree \(n-1\). For a root \(\beta\) of \(h\)
the norm of \(g(\beta)\) to \(\F_q\) is
\((-16d)^{n-1} h(\alpha_1)h(\alpha_2)\), where the
\(\alpha_i\) are the two roots of \(g\). The product
of the two values of \(h\) is the norm of its residue
in the separable quadratic algebra modulo \(g\). The
norm on units is surjective in the split and nonsplit
cases. Choose this residue to make the first norm
one. By Euler's criterion \(g(\beta)\) is then a square.
All roots and square roots lift in odd unramified degree.

\paragraph{Ramification and real roots.}
Make \(f\) irreducible modulo \(U\). Modulo \(Q\)
prescribe \(Y^2h\), with \(h\) irreducible of degree
\(n-2\), and choose the constant coefficient modulo
\(Q^2\) of valuation one. The lifted quadratic factor
is Eisenstein, and inertia projects to a transposition.
At \(T\) prescribe a simple linear root at one of the
two zeros of \(g\) and make the other factor irreducible
of degree \(n-1\). Choose the constant modulo \(T^2\)
so that the value of \(f\) at the lifted zero of \(g\)
has valuation exactly one. Both derivatives are units
at the common residue. Thus exactly one radicand has
valuation one and the others are units. Inertia
interchanges just one pair of square roots.

All congruences use a fixed modulus \(m_0\) independent
of \(n\), with exponents two at \(Q,T\) and one
elsewhere. Lift by the Chinese remainder theorem
using the monic integral basis \(1,C_1,C_2,\ldots\)
for the correction \(f-C_n\), of degree at most
\(n-l-1\), with coefficients in this basis bounded
by \(m_0\). On \([-4,4]\) the correction is bounded by
\(m_0(1+\sum_{j=1}^{n-l-1}2^{j+1})<2^{n+1}\) for
large \(n\).
 Alternating signs at the \(n+1\) points
\(4\cos(j\pi/n)\) give distinct real roots in \((-4,4)\).
All radicands are totally positive, giving the required
integral points \((\sqrt{g(\theta)},4\theta)\).
The field \(L\) obtained by adjoining all these entries
is Galois.

On the roots of \(f\), the reductions at \(U,p\)
give transitivity and an \((n-1)\)-cycle. The action
is doubly transitive, so conjugates of the transposition
from \(Q\) generate \(S_n\). Conjugates of the inertia
interchange from \(T\) give all independent sign
changes. Hence these two inertia groups normally
generate the full group \(\F_2^n\rtimes S_n\), which
proves (iii). All choices can be made by search over
increasing even \(n\) and finite residue classes.
\end{proof}

\paragraph{The infinite field.}
Fix a standard effective list \((W_i)_{i\ge0}\) of
computably enumerable subsets of the nonnegative
integers with padding, so that each program has
effectively available arbitrarily large equivalent
indices. Arrange that \(W_0\) is many-one complete and contains
zero. Use a computable ordering of triples
\((i,e,k)\) by increasing sum and then lexicographically.
The \(s\)-th triple, starting at zero, has \(i\le s\).
The last coordinate \(k\) gives infinitely many distinct
primes for the same question. Fix a computable exhaustive
list of finite Galois extensions of \(\Q\) in a computable
algebraic closure, for instance splitting fields of integer
polynomials.

Start with \(F_{-1}=\Q(\sqrt2)\). At stage \(s\)
perform the following steps.
\begin{enumerate}
\item Choose a prime \(d_s\equiv1\bmod24\) greater
than \(s\), all earlier named primes and all ramified
primes in \(F_{s-1}\). Require complete splitting
in \(F_{s-1}\Q(\zeta_{24})\), possible by Chebotarev.
Start with \(d_0=73\), which satisfies this condition.
\item For the current triple \((i,e,k)\) select
\(p=p_{i,e,k}>256d_i\), larger than \(s\) and all
previously named primes, by the following rule. Take
the compositum \(D_s\) of \(F_{s-1}\), the first
\(s\) fields of the exhaustive list,
\(\Q(\zeta_{24})\) and \(\Q(\sqrt{d_i})\).
At a place of \(D_s\) over \(d_i\) take a generator
\(\sigma\) of a Sylow \(2\)-subgroup of inertia. This
subgroup is cyclic, since wild inertia has odd order
and tame inertia is cyclic~\cite[Corollary 7.59]{Cheb51}.
Take an unramified \(p\) with Frobenius conjugate to
\(\sigma\), using Chebotarev~\cite[Chapter 8]{Cheb51}.
The restrictions to \(\Q(\zeta_{24})\) and \(F_{s-1}\)
are trivial by unramifiedness at \(d_i\), maintained
below. The restriction to \(\Q(\sqrt{d_i})\) is
nontrivial since \(d_i\) ramifies there. In particular
\(p\equiv1\bmod24,\ \left(\frac{d_i}p\right)=-1\).
For the first assignment take \(p_{0,0,0}=19009\).
Here \(D_0=\Q(\zeta_{24},\sqrt{73})\), so these
congruence and character conditions suffice.
\item For \(d_s\) also choose an auxiliary prime
\(r_s>256d_s\) above the primes named so far, with
\(r_s\equiv1\bmod24\) and \(\left(\frac{d_s}{r_s}\right)=-1\).
Use Lemma~\ref{lem:fields53} for \((d_s,r_s)\)
unconditionally. Next use it for every previously
assigned but unused \((d_i,p_{i,e,k})\) for which
\(e\) has been seen in \(W_i\) by stage \(s\),
in order of assignment, including the current triple
if applicable. A pair is used only once.
\item In each application take \(S\) to contain all
odd primes at most \(s\) and all \(d\)'s, \(p\)'s
and \(r\)'s named so far, except the two primes of
that application. Take \(b\) above every named prime,
\(s\) and every prime ramifying in the current field.
Adjoin the entire Galois field of the lemma. Denote
the resulting field at the end of the stage by \(F_s\).
\end{enumerate}
Put \(F=\bigcup_s F_s\).

\begin{lemma}\label{lem:record53}
The field \(F\) is an infinite computable totally real
Galois extension of \(\Q\). For every number field
\(K\), the compositum \(KF\) is computable and has
a splitting algorithm. The following assertions refer
to all finite layers containing the specified stages.
\begin{enumerate}
\item Every \(d_i\) is unramified throughout. From
stage \(i\) on, its local degrees over \(\Q\) are twice
odd integers, and all subsequent relative local
degrees are odd.
\item At \(p_{i,e,k}\) the layers are unramified, of
odd local degree until the pair is used. If used, its
local degrees thereafter are twice odd integers.
The equation \(x^2+d_i y^2=p_{i,e,k}\) has integral
solutions in \(F\) exactly when \(e\in W_i\). Negative
inputs have no field solutions.
\item At a rational prime \(q\), each step after
stage \(q\) has odd relative local degree except
possibly the step using the assigned prime \(q\)
itself. At two every step after \(F_{-1}\) has odd
relative local degree. These relative assertions
persist after finite base change.
\end{enumerate}
\end{lemma}
\begin{proof}
The local assertions follow by induction, since
unramified local extensions compose by taking the
least common multiple of their degrees. At \(d_i\)
the compulsory use of \(r_i\) has already introduced
the unique unramified quadratic extension. Any later
such contribution at \(d_i\) therefore gives odd
relative degree. All incoming odd local extensions
are Galois, so their degrees after base change still
divide odd numbers. For a negative input \(-d_i\)
is a nonsquare in the residue field at \(p_{i,e,k}\).
Dividing both coordinates by a common uniformiser
power shows that \(x^2+d_i y^2\), if nonzero, has
even valuation there. This contradicts the valuation
one of the target. The positive direction follows
from the integral point in the lemma.

Every incoming field meets the preceding Galois
field trivially by the two new ramified primes
in Lemma~\ref{lem:fields53}(iii), proving infinitude.
For the algorithm take a finite Galois field \(C\)
containing \(K\) and the algebraic numbers to be tested,
including any polynomial coefficients and roots.
Beyond a stage \(s\) larger than every prime ramified
in \(C\), each incoming field is linearly disjoint
even from the compositum of \(C\) with the preceding
field, by the same argument. Thus
\(C\cap KF=C\cap KF_s\). This decides membership
using algebraic number codes. It also ensures that
no new monic factor of a polynomial over \(KF_s\)
whose roots are in \(C\) appears later, because all
its coefficients would be in \(C\).
All operations at finite stages use effective number
field computations. For an assigned Frobenius class
one can search over primes, factor ideals and compare
the induced finite field automorphisms. No bound in
Chebotarev is required.
\end{proof}

\section{The degree of every binary norm problem}
\label{sec:classification53}

Fix a finite extension \(E/F\) and \(\alpha\in E^\times\).
Choose a number field \(K\) with \(\alpha\in K\)
and \(E=KF\). This is possible by taking finitely many
generators, which are algebraic over \(\Q\).
Write \(v\) for a finite place of \(K\), with valuation
normalised to have value group \(\Z\). Use \(e_v\)
for its absolute ramification index.

\begin{definition}\label{def:classes53}
For \(C=E,\Q\) or the positive rational primes
\(\mathcal P\), let
\[
  \mathcal N_C(\alpha)=\{c\in C:\ \exists x,y\in E,\
                                  x^2-\alpha y^2=c\}.
\]
We decide membership with the indicated input domain
using algebraic number codes. Define two sets of indices
\[
 \begin{aligned}
 I&=\{i:\exists v\mid d_i,\quad v(\alpha)\text{ odd},
                                    \ e_v\text{ odd}\},\\
 J&=\{i:\exists v\mid d_i,\quad v(\alpha)\text{ odd},
                                    \ e_v\text{ even}\}.
 \end{aligned}
\]
The two conditions can hold at different places of the
same number field, so these sets can overlap.
For finite \(A\) let \(W(A)=\{\langle i,e\rangle:
i\in A,\ e\in W_i\}\). This is a finite join, with the
empty join computable. We write \(\equiv_T\) for mutual
computability with an oracle.
\end{definition}

The sets \(I,J\) are computable from \(K,\alpha\).
Indeed the increasing primes \(d_i\) need be checked
only under nonzero valuations of \(\alpha\). The sets
do not change on enlarging \(K\) inside \(E\).
Every finite enlargement lies in some \(KF_s\),
unramified over \(K\) above every \(d_i\). This also
compares two choices of \(K\) via their compositum.

\begin{lemma}\label{lem:frob53}
There is a stage after which every newly assigned
\(p=p_{i,e,k}\) is unramified in \(K\), with \(\alpha\)
a unit above \(p\). For these \(p\) the following
conditions are equivalent for each \(j=0,1\).
\begin{enumerate}
\item There is a place \(v\mid d_i\) of \(K\)
with \(v(\alpha)\) odd and \(e_v\) of parity \(j\).
\item There is a place \(w\mid p\) of \(K\)
of residue degree of parity \(j\) at which \(\alpha\)
is a nonsquare unit.
\end{enumerate}
\end{lemma}
\begin{proof}
Take the stage large enough that \(D_s\) contains a
normal closure of \(K(\sqrt{\alpha})\) and that \(p\)
exceeds the primes below all nonzero valuations of
\(\alpha\). Work in \(G=\operatorname{Gal}(D_s/\Q)\).
Let \(A\) be the inertia group chosen at \(d_i\) and
\(P=\langle\sigma\rangle\) its cyclic Sylow \(2\)-subgroup.
Consider embeddings of \(K\) in \(D_s\). For such an
embedding \(\iota\), let \(H\) be the stabiliser of its
image pointwise. Then
\[
             [A:A\cap H]=e_v
\]
for the place induced on \(K\) by \(\iota\) at the
chosen prime over \(d_i\). This is multiplicativity
of ramification indices in the Galois tower above
\(\iota K\)~\cite[Chapters 7--8]{Cheb51}.

Choose a prime over \(p\) whose Frobenius is
\(\sigma\). The place \(w\) it induces through the same
embedding has residue degree
\[
 f_w=[P:P\cap H]\ \ge\ 2^{\nu_2(e_v)} ,
\]
since this is the orbit length of \(\iota\) and
\(P\cap H\) is a \(2\)-subgroup of \(A\cap H\).
Equality holds when \(P\cap H\) is Sylow in \(A\cap H\).
For every given \(v\) we may arrange equality by
translating \(\iota\) under \(A\), putting a Sylow
\(2\)-subgroup of \(A\cap H\) inside \(P\) by
conjugation. This translation preserves \(v\).

Consider the sign character of \(H\) acting on
\(\sqrt{\iota(\alpha)}\). On \(A\cap H\) it is nontrivial
precisely when \(v(\alpha)\) is odd, since the residue
characteristic at \(d_i\) is odd and a quadratic
extension by a unit is unramified or trivial.
On \(P\cap H=\langle\sigma^{f_w}\rangle\) it is
nontrivial precisely when \(\alpha\) is a nonsquare
unit at \(w\), by unramified Frobenius at \(p\).
A nontrivial sign character on \(A\cap H\) is nontrivial
on every Sylow \(2\)-subgroup and trivial on every
smaller \(2\)-subgroup. Indeed those Sylow subgroups
are cyclic, and a proper subgroup of a cyclic
\(2\)-group is contained in its subgroup of squares.
Thus nonsquareness at \(w\) forces equality in the
index bound, and the embedding with equality gives
the converse. All places over each prime are obtained
by embeddings, proving the lemma.
\end{proof}

\begin{lemma}\label{lem:local53}
Take an assigned prime as in Lemma~\ref{lem:frob53}
and a place \(w\mid p\) with \(\alpha\) a nonsquare
unit. It becomes a square in some layer of \(KF\)
above \(w\) if and only if \(f_w\) is odd and
\(e\in W_i\). In that case it becomes a square
at every place over \(w\) once the pair is used.
\end{lemma}
\begin{proof}
Every local extension at \(p\) in question is unramified.
For a finite layer \(F_s\) of local degree \(m_s\)
the compositum with \(K_w\) has relative degree
\(m_s/\gcd(m_s,f_w)\). A nonsquare unit becomes a
square exactly when that relative degree is even.
Use Lemma~\ref{lem:record53}(ii).
\end{proof}

\begin{theorem}\label{th:classes53}
For the field \(F\) of Lemma~\ref{lem:record53}, every
finite extension \(E/F\) and every \(\alpha\in E^\times\)
satisfy
\[
 \mathcal N_E(\alpha)\equiv_T W(I),\qquad
 \mathcal N_{\Q}(\alpha)\equiv_T
 \mathcal N_{\mathcal P}(\alpha)\equiv_T W(I\setminus J).
\]
There is no reality assumption on \(E\).
\end{theorem}
\begin{proof}
We recall the finite local tests. For \(c\ne0\),
representation by \(x^2-\alpha y^2\) is equivalent
to isotropy of \(\langle1,-\alpha,-c\rangle\).
If an isotropic vector has last entry zero, then
\(\alpha\) is a square and every target is represented.
Over a number field the Hasse--Minkowski theorem
and effective local isotropy tests apply~\cite{Quad51}.
At an odd finite place where \(\alpha\) is a unit,
either \(\alpha\) is a square or exactly the targets
of even valuation are represented. Indeed in the
nonsquare case necessity follows by scaling, and a
unit is represented by the finite field norm and
Hensel lifting. We can decide \(c=0\) immediately.

\paragraph{Upper bounds.}
Fix \(s_0\) so that Lemma~\ref{lem:frob53} applies to
all assignments made after \(s_0\), taking \(s_0\)
above all primes under nonzero valuations of \(\alpha\).
Choose \(s_1\ge s_0\) to include the uses of all pairs
assigned by \(s_0\) that are ever used. No such closure
is required of \(s_1\) itself.
Use \(s_1\) as a finite constant for the fixed \(K,\alpha\).
We assert a Turing degree for each problem separately.
A uniform algorithm for finding the last such early
use is unnecessary.

Given \(c\in E^\times\), take a layer \(KF_t\)
containing it, beyond this constant. Let \(S_c\)
contain two and the rational primes below nonzero
valuations of \(\alpha,c\) there. Outside \(S_c\)
there is already local solubility. Pass at least
through stage \(\max S_c\), so every assignment
of a prime in \(S_c\) has been made and every later
step has odd relative local degree at these primes
except possibly a use of the prime itself.
For the full target problem ask the oracle for
\(W(I)\) about such assigned primes whose index
\(i\) belongs to \(I\), and wait for all affirmative
uses.

Now perform the number field test in the resulting
layer. A positive answer persists. A real obstruction
persists since all new factors are totally real.
An obstruction at a finite place survives every
extension of odd degree. For the binary norm this
follows directly by taking norms back. If \(\alpha\)
is a nonsquare in the local field, it stays so in
odd degree \(m\), and transitivity of norms in the
compositum with the quadratic extension makes \(c^m\)
a norm whenever \(c\) becomes one. Dividing by the
norm \(c^{m-1}\) proves the assertion.

It remains to check a possible future use at an
assigned \(p\) with \(i\notin I\). If \(\alpha\)
is a nonsquare unit at a place of \(K\) over \(p\),
the residue degree there is even by
Lemma~\ref{lem:frob53}. Thus even this step cannot
change the local answer by Lemma~\ref{lem:local53}
and preservation of valuations in unramified extensions.
A square already represents all targets. This proves
the first upper bound.

For rational targets the additional indices \(i\in I\cap J\)
require no oracle. At any such late assignment \(p\)
there is a nonsquare unit place of even residue degree.
If \(v_p(c)\) is odd this place permanently excludes
\(c\). If \(v_p(c)\) is even, every place above \(p\)
already represents \(c\), since all ramification
indices there are one. Thus an oracle for
\(W(I\setminus J)\) suffices. The same holds for
prime targets.

\paragraph{Prime targets.}
For \(i\in I\setminus J\), and any \(e\), choose a
sufficiently late \(p_{i,e,k}\) as \(k\) increases.
We require that \(p\) be a square in \(\Q_r\) at
every rational prime \(r\ne d_i\) under a nonzero
valuation of \(\alpha\), and at \(2\).
These are effective conditions. They hold eventually,
since \(p\equiv1\bmod8\) and each \(\Q(\zeta_r)\)
for odd \(r\ne d_i\) is eventually included in \(D_s\)
and is unramified at \(d_i\). Its Frobenius restriction
is therefore trivial, giving \(p\equiv1\bmod r\).
At \(d_i\), \(p\) becomes a square in the compulsory
unramified extension of even degree at stage \(i\).

Every other place except those over \(p\) already
represents \(p\), using positivity at the real places.
Over \(p\) there is at least one nonsquare unit place
and all such places have odd residue degree.
Lemmas~\ref{lem:frob53} and~\ref{lem:local53} show
that a negative input leaves an obstruction there,
while a positive input removes every obstruction in
a finite layer. Hasse--Minkowski gives the required
equivalence. This proves both lower bounds for rational
and prime targets.

\paragraph{Separate places over one rational prime.}
For the full lower bound fix \(i\in I\), allowing
\(i\in J\). For a given \(e\) take successively
the late primes \(p_{i,e,k}\). Above each choose a
prime ideal \(\mathfrak p_k\) of \(K\) of odd residue
degree at which \(\alpha\) is a nonsquare unit.
Such places exist and can be found effectively.
A target of valuation one at this place and zero
at the other places over the same prime will avoid
any permanent obstruction there.

Let \(T_0\) consist of the finite places of \(K\)
above two or with nonzero valuation of \(\alpha\).
Use the ray class group with all real places and
finite part \(\prod_{v\in T_0}\mathfrak p_v^{2v(2)+1}\).
Discard the finitely many rational primes below \(T_0\).
This group is finite by finiteness of the class group
and the finite residue and sign groups. Thus for two
distinct \(k,l\) the quotient
\(\mathfrak p_k\mathfrak p_l^{-1}\) is principal
with a totally positive generator \(c\) congruent to
one at the indicated prime powers. In the absence
of real embeddings no positivity condition is imposed.
Find such a pair and generator by dovetailing finite
ideal tests and enumeration in \(K\). At \(T_0\)
the generator is locally square by Hensel's lemma.

The only possible obstructions are the two chosen
places where the valuations are \(1,-1\).
For \(e\notin W_i\) both persist. For \(e\in W_i\)
both vanish once the two corresponding pairs have
been used. The same local and global argument proves
\(c\in\mathcal N_E(\alpha)\) exactly in the latter
case. Even \(c\) can be made integral in \(K\) by
multiplying by the square of a common denominator.
These reductions for the finite set \(I\) combine
to prove the theorem.
\end{proof}

\begin{corollary}\label{cor:conj53}
For a set \(V\), write \(V^\land\) for the finite lists
of members of \(V\), including the empty list. If the
join on the corresponding right hand side is noncomputable,
we have the many-one equivalences
\[
\begin{aligned}
 \mathcal N_E(\alpha)&\equiv_m W(I)^\land,\\
 \mathcal N_\Q(\alpha)&\equiv_m W(I\setminus J)^\land,\qquad
 \mathcal N_{\mathcal P}(\alpha)\equiv_m W(I\setminus J).
\end{aligned}
\]
Here a many-one reduction is one computable map taking
positive inputs to positive inputs and negative inputs to
negative inputs.
\end{corollary}
\begin{proof}
Fix \(K,\alpha,s_1\) as in the preceding proof. The
reductions may depend on these constants.
Use the layer in the upper bound just before asking the
oracle. List all local obstructions there. Each is permanent
or is at a late assigned prime not yet used, over a nonsquare
unit place of odd residue degree. In the latter case it
disappears exactly upon the corresponding affirmative
answer. For a rational target an index in \(I\cap J\)
causing any obstruction also causes a permanent one.
Thus a permanent obstruction gives a fixed negative
answer, and otherwise the finite list of queries must
all be affirmative. For a prime target only the target
itself can supply such a query, because all late
assignments avoid the support of \(\alpha\).

In the other direction take the product of the targets
constructed for the individual questions, always choosing
new rational primes outside previous supports. In the
full problem use the quotients before clearing denominators.
At each chosen place every other factor is locally a norm,
so no obstruction is cancelled. At every other place
the product remains a norm locally in a common finite
layer, apart from the possible obstructions just specified.
The empty product is one. Noncomputability guarantees
both a positive and a negative instance for the fixed
outputs of these reductions, including malformed inputs.
\end{proof}

\begin{corollary}\label{cor:forms53}
The full target classification extends to every
nondegenerate binary quadratic form over \(E\).
Whenever the full target set is noncomputable, its
complement in \(E\) is not Diophantine over \(E\).
\end{corollary}
\begin{proof}
Diagonalise and divide by the first coefficient,
applying the same scaling to the target. Diophantine
sets over a computable field are computably enumerable.
Enumerating both a set and its complement decides it.
\end{proof}

\section{Changing the targets and the number of variables}
\label{sec:degrees53}

\begin{theorem}\label{th:gap53}
Let \(\mathbf a\le_T\mathbf b\) be computably enumerable
Turing degrees. Some totally real quadratic extension
\(E/F\) and some \(\alpha\in\mathcal O_E\setminus\{0\}\)
satisfy
\[
 \deg_T\mathcal N_{\mathcal P}(\alpha)
 =\deg_T\mathcal N_\Q(\alpha)=\mathbf a,\qquad
 \deg_T\mathcal N_E(\alpha)=\mathbf b .
\]
Here \(\mathcal O_E\) consists of the elements of \(E\)
integral over \(\Z\). A strict inequality never occurs
over \(F\) itself.
\end{theorem}
\begin{proof}
Choose distinct \(i,j\) so that \(W_i,W_j\) have degrees
\(\mathbf b,\mathbf a\), respectively. The prime \(d_i\)
splits in \(\Q(\sqrt2)\). Write \(d_i=\gamma\bar\gamma\)
with \(\gamma\) totally positive in \(\Z[\sqrt2]\),
where the bar denotes conjugation. Indeed rounding both
coefficients gives an error of absolute norm at most
\(1/2\), so this ring is norm Euclidean. A generator
of one prime over \(d_i\) may be adjusted by \(1+\sqrt2\)
of norm \(-1\) and by \(-1\) to have the required signs.

Set
\[
 K=\Q(\sqrt2,\sqrt{\gamma}),\qquad
 E=F(\sqrt{\gamma}),\qquad \alpha=-d_j\sqrt{\gamma}\,\bar\gamma .
\]
At the prime of \(\gamma\) the ramification index in
\(K\) is two, with \(v(\alpha)=1\). At every prime above
\(\bar\gamma\) the index is one, again with \(v(\alpha)=1\).
Only primes above \(2,d_i\) can ramify in \(K\), so at
\(d_j\) both the index and the valuation are one.
There are no other marked prime divisors of \(\alpha\).
As \(F\) is unramified at \(d_i\), \(\sqrt{\gamma}\)
does not lie in \(F\). Thus the extension is quadratic
and totally real. Theorem~\ref{th:classes53} applies with
\(I=\{i,j\}\) and \(J=\{i\}\). The full join has degree
\(\mathbf b\) since \(\mathbf a\le_T\mathbf b\).
Over \(F\) every admissible \(K\) is unramified at each
marked prime, so \(J\) is empty.
\end{proof}

\begin{example}\label{ex:gap53}
Take \(i=0,\ \gamma=9+2\sqrt2\), and omit \(d_j\)
from the coefficient, giving \(\alpha=-\sqrt\gamma\,\bar\gamma\).
Now \(I=J=\{0\}\). The rational target problem is
computable while the full problem is complete.
At \(p=19009\) the two residues of \(\sqrt2\) are
\(\pm8489\). For \(+8489\) the residue of \(\gamma\)
is \(16987\), with square roots \(\pm7654\), and
the two values of \(\alpha\) are \(\pm7771\), both
nonsquares. For \(-8489\), \(\gamma\) becomes the
nonsquare \(2040\), giving one place of degree two.
There the norm of the residue of \(\alpha\) is
\(-2040\cdot16987^2\equiv14543\bmod p\), a nonsquare.
This place therefore keeps the obstruction to
representing \(p\) even after \(p_{0,0,0}\) has been
used. Yet \(x^2+73y^2=p\) has an integral solution
in \(F\) because \(0\in W_0\).
\end{example}

\begin{theorem}\label{th:many53}
Fix any finite extension \(E=KF\) of \(F\). For every
\(i\) such that \(d_i\) is unramified in \(K\), the form
\(X^2+d_iY^2\) represents a set of targets of Turing
degree \(W_i\), whether the targets range over \(E\),
over \(\Q\) or over the positive rational primes and
the coordinates range over \(E\).

For each such \(i\) there is a computable sequence of
distinct primes \(p=p(e)\) for which each of the equations
below, with \(d=d_i\), is soluble exactly when \(e\in W_i\).
\begin{equation}\label{eq:arity53}
\begin{aligned}
 X^2+dY^2&=p,\\
 X^2+dY^2&=p(1+dZ^2),\\
 X^2+dY^2&=p\big(Z^2+d(ZT-1)^2\big).
\end{aligned}
\end{equation}
This holds over every ring between \(\mathcal O_E\)
and \(E\), including both endpoints. In the last two
families the hypersurfaces are smooth and geometrically
integral, with Zariski dense \(\mathcal O_E\)-points
on affirmative inputs. The same assertions hold over
\(\mathcal O_E\) for the smooth affine quadric
\begin{equation}\label{eq:quad53}
 X^2+dY^2=p(1+dZ^2+2pdT^2).
\end{equation}
In contrast, this last quadric always has a rational point.
\end{theorem}
\begin{proof}
For \(\alpha=-d_i\) we have \(I=\{i\}\) and
\(J=\varnothing\), proving the first assertion.
For each \(e\) take the first \(p_{i,e,k}\) splitting
completely in the normal closure of \(K\). This is an
effective search. The closure is unramified at \(d_i\)
since all local conjugates are unramified. Hence the
chosen inertia acts trivially on it as soon as it
occurs in \(D_s\). On a negative input there are places
above \(p\) in every finite layer \(KF_s\) with
\(v(p)=1\) and \(-d\) a nonsquare unit, by
Lemma~\ref{lem:record53}. A nonzero value of the left
side has even valuation. Each factor multiplying \(p\)
in~\eqref{eq:arity53} is a nonzero norm there, also of
even valuation. In~\eqref{eq:quad53} the factor is a
unit for integral inputs, since \(1+dZ^2\) cannot vanish
in the residue field. This excludes the stated points.

On an affirmative input choose integral entries
\((x,y)\) in \(F\) giving \(x^2+dy^2=p\). They give
points of the ternary quadric and~\eqref{eq:quad53}
by setting the extra coordinates equal to zero.
On the last hypersurface of~\eqref{eq:arity53} take
\((X,Y,Z,T)=(-dy,x,0,t)\) for every \(t\in\Z\).
The quadrics have nonsingular projective closures by
the diagonal matrices. The remaining hypersurface
has equation \(UV=p(Z^2+d(ZT-1)^2)\) after an invertible
linear change over the algebraic closure. It is irreducible
by primitivity in \(U\). On the zero set of the right
side \(Z\) and \(ZT-1\) are both nonzero, making the
derivative in \(T\) nonzero. This proves smoothness.

\paragraph{Density.}
For a positive nonsquare integer \(D\), integral solutions
of \(u^2-Dv^2=1\) congruent to \((1,0)\) modulo a given
positive integer form a Zariski dense subset of this
irreducible curve. Indeed Pell's theorem gives a unit
of infinite order and a positive power is one modulo
the given integer. The tangent direction at the identity
is variation of \(v\). We use products of these curves
acting successively. If the resulting map to a smooth
irreducible variety has surjective differential at the
identity tuple, it is dominant in characteristic zero.
The images of the indicated integral tuples are then
Zariski dense.

For the ternary equation use the transformations
\((a,b)\mapsto(ua+Dvb,va+ub)\) on \((X,Z)\)
and \((Y,Z)\) with \(D=pd,p\), respectively.
We have \(x\ne0\) since \(p/d\) has odd valuation at
\(d\) in \(F\). One transformation therefore gives
\(XZ\ne0\). At this point the two tangent directions
\((pdZ,0,X)\) and \((0,pZ,Y)\) are independent.
For~\eqref{eq:quad53} at the same point with \(T=0\)
add the transformation on \((X,T)\) with
\(D=2p^2d\), a nonsquare. Its \(T\)-component in
the differential is \(X\ne0\). This proves density
for both quadrics.

For the remaining equation fix \(T=t\in\Z\), write
\(A=1+dt^2,\ H=AZ-dt\) and complete the square to get
\[
                A(X^2+dY^2)-pH^2=pd .
\]
Since \(-d\) is nonsquare modulo \(p\), \(p\nmid A\).
For \(a=X,Y\) take \(C=A,Ad\), respectively, and use
\[
             (a,H)\longmapsto(ua+pvH,Cva+uH),
                 \qquad u^2-pCv^2=1.
\]
The integers \(pC\) are nonsquares. Imposing
\((u,v)\equiv(1,0)\bmod A\) preserves the congruence
of \(H\) and hence integrality of \(Z\).
If \(H=0\) initially, apply one transformation with
\(a\ne0,\ v\ne0\). Now the two tangent vectors have
independent projections to the \(X,Y\)-plane since
\(pH\ne0\). This gives density in each of infinitely
many irreducible surface fibres, hence on the threefold.
Finally the homogenisation of~\eqref{eq:quad53} is
an indefinite rational form of rank five, isotropic
by Meyer's theorem. Its smooth projective quadric
is rational by projection from a rational point, so
its nonempty affine open has rational points.
\end{proof}

\begin{corollary}\label{cor:index53}
In every fixed finite extension \(E/F\), every
computably enumerable Turing degree occurs in each of
the three target problems, already with \(\alpha\) the
negative of a rational prime. For each problem the set of
positive primes \(d\) for which the problem at \(-d\)
is decidable is \(\Sigma^0_3\)-complete under many-one
reductions. The same assertion holds for the set of all
nonzero coefficients giving decidability.
\end{corollary}
\begin{proof}
Only finitely many \(d_i\) ramify in \(K\). Effective
padding and Theorem~\ref{th:many53} prove the first
claim and reduce the index set of computable \(W_i\)
to each proposed index set. Membership in the latter
sets is \(\Sigma^0_3\), since the target sets are uniformly
computably enumerable. One asks for an index of an
enumerator for the complement. Disjointness is universal
over stages and covering every input has the form
\(\forall n\,\exists t\) with computable matrix.

For completeness take any predicate
\(\exists u\,\forall v\,\exists t\,R(a,u,v,t)\)
with computable \(R\). Enumerate a set depending on \(a\)
as follows. At stage \(s\) introduce a marker with
index \(s\). Assign markers consecutive fresh numbers
starting at zero. For each \(u\le s\) compute the length
of the longest initial segment of \(v<s\) verified with
witnesses \(t\le s\). When the length increases from
the preceding stage, enumerate the values of all current
markers with indices at least \(u\), replacing each by
a fresh number. Also enumerate the value and permanently
retire each marker whose index has appeared in a fixed
noncomputable halting set by that stage.

If some \(u\) succeeds, every number assigned to an
index at least \(u\) is eventually enumerated. At most
\(u\) numbers are omitted since fresh numbers are used
consecutively. Otherwise each nonhalting index eventually
has a permanent marker. From a membership oracle for
the enumerated set one can then decide halting. Simulate
until the given index halts or a current marker for it
is found outside the set. One alternative must occur
and a marker omitted forever excludes halting. This proves
the required hardness uniformly in \(a\).
\end{proof}

In particular a single quadratic in two unknowns gives
an undecidable family over \(E\) and over \(\mathcal O_E\).
A univariate equation is decidable by factorisation
over \(E\) and testing integrality of the roots when
required. Linear equations over \(\mathcal O_E\) reduce
to membership in the ideal of the coefficients in a
finite layer containing the data. An ideal membership
failure persists at a place where the constant has
strictly smaller valuation than every coefficient,
since extending the valuation scales them all equally.
The zero ideal is checked separately. Over \(E\) a
linear equation is immediate. Thus both degree and
number of variables are minimal on these two domains.

\section*{Reproducing the example}
Run \path{python3 -B checks/check_norm53.py} with
assertions enabled and compare \path{checks/norm53.json}
apart from the interpreter version. The script checks
trial division, finite field roots and the characters
in Example~\ref{ex:gap53}. It does not compute the tower
or test the infinite decision results.\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}